\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,68,102}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Residual bounds for the Kneser exit law on a welded strip},pdfauthor={Etsuo Kato}}
\title{\vspace{-2em}\bfseries Residual bounds for the Kneser exit law\\ on a welded strip}
\author{Etsuo Kato}
\date{3 January 2027}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\maketitle
\begin{abstract}
We give a two-sided error bound for harmonic measure at the filled end of the exponential phase cell. A periodic trial function with a constant cap and a divergence-free flux give a computable energy residual. A cross-section argument converts this residual and the angular derivative norm on a top band into a pointwise bound at the end. A second estimate uses a unit-flow dual field and a potential growing linearly at the end. Their individual energies are infinite, but their mismatch has finite energy and yields a product bound. A midpoint correction halves the product radius. Continuous ramps then bound interval probabilities without solving an infinite-energy Dirichlet problem. We report ordinary floating-point computations separately from the certification procedure. The numerical digits reported here have not been interval certified.
\end{abstract}

\section{Geometry and the target}\label{sec:1}

We study the normalized Kneser Abel coordinate $S_K$ at base $e$, with $S_K(1)=0$ and $S_K(e^x)=S_K(x)+1$ \cite{Kato,Kneser}. Complementary energy and bounds on Dirichlet solutions have a long history \cite{PragerSynge,Greenberg,Synge}. Our contribution is to express the exponential welding in explicit periodic coordinates and to evaluate harmonic measure at the filled point by two residual estimates. The second estimate uses established techniques for goal-oriented bounds \cite{Ladeveze}. Grätsch and Hartmann \cite{Gratsch} separate the fundamental solution from the regular part of a Green function for pointwise estimation. Chamoin and Ladevèze \cite{Chamoin} incorporate analytical Green functions into adjoint calculations for local outputs. Here the singularity lies at the point filled in after exponential welding. We identify the explicit potential and flux there as $\kappa\xi$ and $K_\infty$ and bound the remaining infinite tail in \eqref{eq:8}. High-precision computations of tetration are available \cite{Kouznetsov,Paulsen}. Seo \cite{Seo} reports ball-arithmetic enclosures used to study exponential convexity of the derivative and separately describes floating-point computations of Kneser's solution at base $e$. Our objective is to bound the exit probability from trial fields.

Write $L=a+id$ for the upper half-plane fixed point of the principal logarithm, $R=e^a=|L|$. Here $a=d\cot d$ and $d$ is the unique root of $F(d)=\log(d/\sin d)-d\cot d$ in $(0,\pi/2)$. Indeed $F(0+)=-1$, $F(\pi/2)>0$, and $F'(d)=((d\cot d-1)^2+d^2)/d>0$.

The phase cell is the part of $|z|\le R$ with $\Re z\ge a,\Im z\ge0$, omitting $L$. Identify $a+iy$ and $\exp(a+iy)$ for $0\le y<d$. The bottom interval $[a,R]$ becomes the exit circle. The removed end fills conformally by a point $o$ \cite[Lemma 7.3]{Kato}. The exit law at $o$ is harmonic measure $\omega_o$. For $a\le x\le R$,
\begin{equation}\label{eq:1}
S_K(x)=\omega_o([a,x])-\omega_o([a,1]).
\end{equation}
Indeed the angular coordinate on the bottom is $2\pi S_K$ up to a rotation, increases by one turn, and carries $\omega_o$ to uniform measure \cite[Theorem 7.4]{Kato}. For $x\in[0,a)$ use $S_K(x)=S_K(e^x)-1$. Computation of signed arcs from $1$ to $x$ avoids subtracting two uncertain distribution functions.

We call the following strip with sides identified by the exponential map the \emph{welded strip}. In coordinate order $(v,\xi)$ use a vertical coordinate $\xi\ge0$ and periodic horizontal coordinate $0\le v\le d$. Put
\begin{equation}\label{eq:2}
t=\tanh(\xi/2),\quad f(\xi)=\log\frac{\sin(d(1+t)/2)}{\sin(d(1-t)/2)},
 \qquad u=\xi+(v/d)(f(\xi)-\xi).
\end{equation}
The physical point is
\[
z=a+d\frac{\sin v+i\sinh u}{\cosh u+\cos v}.
\]
Before the shear this is $a+d\tan((v+iu)/2)$. The edge $v=0$ gives $a+id t$. Substituting $u=f(\xi)$ at $v=d$ gives $R e^{idt}$ by the sine addition formulas. Thus matching equal heights implements exactly the conformal welding. The bottom spans $[a,R]$ since $\cot d+\tan(d/2)=1/\sin d$. The tangent is a Möbius transform of $\exp(i(v+iu))$, injective on this strip of width less than $2\pi$. Its boundary and limit at infinity therefore give the stated cell. The shear onto the unsheared half-strip is bijective since $u(v,0)=0$ and $u_\xi\ge a>0$ as shown below.

Write $p=u_\xi$, $q=u_v$. Conformal invariance and a change of variables give the energy matrix
\begin{equation}\label{eq:3}
A=\begin{pmatrix}p&-q\\-q&(1+q^2)/p\end{pmatrix},\qquad \det A=1.
\end{equation}
Writing $w=(1+t)/2$ gives
\[
f'=(1-w)(dw)\cot(dw)+w[d(1-w)]\cot(d(1-w)).
\]
Since $x\cot x$ decreases on $(0,d]$, $a\le f'\le1$ and $a\le p\le1$. Since $f'\le1$, $f-\xi$ decreases from zero to $\log(\sin d/d)=-a$, where the limit follows by factoring the sines. Thus $-Q\le q\le0$ for $Q=a/d$. By trace and determinant,
\[
B^{-1}\mathrm{Id}\le A\le B\mathrm{Id},\qquad B=1+(1+a^2/d^2)/a\simeq4.3213.
\]
Across the periodic join the divergence form is interpreted weakly. Matching scalar values alone would not enforce the required flux condition.

\section{A certificate at the filled point}\label{sec:2}

Write $\Omega$ for the half-cylinder. Let $g$ be Lipschitz and periodic on the bottom, and $U$ its harmonic extension on the filled cell, pulled back to the strip. It is continuous at the end and minimizes energy. Indeed $g$ has a finite-energy extension by a linear cutoff in height, the disk Dirichlet principle applies, and a point has zero Dirichlet capacity in two dimensions. Concretely a bounded test at the end can be cut off over an interval of length $M$ with added cutoff energy $O(M^{-1})$.

Write $\|X\|_A^2=\int_\Omega X^\top A X$. Choose a continuous periodic finite-energy trial $V$ with exact trace $g$, constant $c$ for $\xi\ge H$. Choose a periodic square-integrable flux $J=(J_v,J_\xi)$ vanishing for $\xi>H$. Require $\int_\Omega J\cdot\nabla\phi=0$ for all smooth periodic tests compactly supported in the open cylinder $\xi>0$. This imposes normal continuity across the seam and zero normal trace at the cap, leaving the bottom flux free. Define
\begin{equation}\label{eq:4}
\eta^2=\int_{0}^{H}\int_0^d
 (A\nabla V-J)^\top A^{-1}(A\nabla V-J)\,dv\,d\xi.
\end{equation}
For $0<h\le H$ let $D_h=[0,d]\times[H-h,H]$ and $T_h=\|V_v\|_{L^2(D_h)}$ with $v$ differentiation at fixed $\xi$. Put $\beta_h=\sup_{D_h}(1+q^2)/p\le B-1$.

\begin{theorem}\label{res:1}
The target integral satisfies
\begin{equation}\label{eq:5}
\left|\int g\,d\omega_o-c\right|
 \le \sqrt{\frac{H+f(H)}{2d}}\,\eta
       +\frac12\sqrt{\frac dh}\,(T_h+\sqrt{\beta_h}\,\eta).
\end{equation}
All terms on the right use only the trial pair and the explicit geometry.

\end{theorem}
\begin{proof} Let $e=V-U$. Orthogonality of $A\nabla U$ and $J$ separately to $\nabla e$ follows from harmonicity and the zero trace of $e$ at the bottom. For the first identity use the cutoff noted above; for the second use compact vertical support. Consequently
\[
\|\nabla e\|_A^2=\int (A\nabla V-J)\cdot\nabla e
 \le\eta\|\nabla e\|_A .
\]
This is the complementary energy step of the Prager--Synge method \cite{PragerSynge,Synge}. Write a bar for the horizontal mean. Since $\bar e(0)=0$, apply weighted Cauchy--Schwarz with the constant vector $(0,1/d)$ on the truncated cylinder. Using $(A^{-1})_{22}=p$ gives
\[
|c-\bar U(H)|=|\bar e(H)|
 \le\left(\int_0^H\int_0^d p/d^2\,dv\,d\xi\right)^{1/2}\eta
 =\sqrt{\frac{H+f(H)}{2d}}\,\eta .
\]
Likewise $(A^{-1})_{11}=(1+q^2)/p$ gives $\|e_v\|_{L^2(D_h)}\le\sqrt{\beta_h}\eta$. By averaging, some regular slice in the band has angular derivative norm for $U$ at most $h^{-1/2}(T_h+\sqrt{\beta_h}\eta)$. On a circle the two paths between a minimum and a maximum each contribute at least the oscillation to the total variation. Hence the oscillation is bounded by $\sqrt d/2$ times this slice norm. The maximum principle above the slice, including the filled point, places both $U(o)$ and $\bar U(H)$ in that range. This proves \eqref{eq:5}. \end{proof}

The theorem uses no pointwise Sobolev embedding in dimension two. The maximum principle is applied only to the exact harmonic function.

\begin{corollary}[bracketing an arc]\label{res:2}
For a proper arc $I$ of positive length in $v$, take $0<2r\le\min(|I|,d-|I|)$ and choose $0\le g_-\le\mathbf1_I\le g_+\le1$ by linear ramps in $v$ of width $r$, inside and outside the endpoints respectively. If $(c_\pm,E_\pm)$ are the cap values and bounds in Theorem~\ref{res:1}, then
\[
\max(0,c_--E_-)\le\omega_o(I)\le\min(1,c_++E_+).
\]
The smoothing gap tends to zero as $r\downarrow0$ because harmonic measure has no boundary atoms. This interval has no unknown density constant. For negative signed arcs reverse and negate the endpoints.

\end{corollary}
\section{Can the bounds shrink?}\label{sec:3}

\subsection{Convergence of the section estimate}\label{sec:3.1}

\begin{proposition}\label{res:3}
For each fixed Lipschitz datum, there exist admissible trial pairs with $H\to\infty$, $h=1$, for which the right side of Theorem~\ref{res:1} tends to zero.

\end{proposition}
\begin{proof} Let $\mathcal E(\tau)$ denote the exact energy above height $\tau$. At almost every slice, extend its trace linearly to its horizontal average in one unit of height and constantly thereafter. The periodic Poincaré inequality bounds this competitor's energy by
\[
B(1/3+d^2/(4\pi^2))\int_0^d |U_v(v,\tau)|^2\,dv .
\]
Minimality gives $\mathcal E(\tau)\le C[-\mathcal E'(\tau)]$ with $C=B^2(1/3+d^2/(4\pi^2))$. Hence $\mathcal E(\tau)\le \mathcal E(0)e^{-\tau/C}$. Choose a regular height $\tau\in[H-1,H-1/2]$ with slice energy at most $2\mathcal E(H-1)$. Replace $U$ above $\tau$ by linear interpolation from the trace at $\tau$ to the constant $\bar U(\tau)$ at height $H$ and a constant beyond. The same estimate with interval length between $1/2$ and $1$ controls its energy there.

The exact flux $A\nabla U$ has zero net vertical flow: its integral across a slice is constant by divergence and zero by square integrability. Hence it has a periodic stream function $\psi$ with $J=(\partial_\xi\psi,-\partial_v\psi)$. To see this, integrate the negative vertical component in $v$ and adjust the additive function of height using the horizontal component; the compatibility equation is divergence zero. The same construction in distributions gives a locally $H^1$ potential. The slice energy also controls $\|\psi_v(\cdot,\tau)\|_2^2$ by ellipticity. Interpolate the stream function from its trace at $\tau$ to its mean at that same slice over $[\tau,H]$ and extend constantly. Its rotated gradient gives an admissible flux. Below $\tau$ the residual is zero, above $\tau$ both energies are $O(\mathcal E(H-1))$. The angular trial norm on the entire last unit is also $O(\sqrt{\mathcal E(H-1)})$. Exponential decay absorbs the height factor. \end{proof}

For piecewise linear ramps one can put the breakpoints on a periodic triangulation. On each fixed truncated cylinder, continuous piecewise linear approximants converge in $H^1$ for the two potentials with their prescribed constant top traces and, for the primal variable, prescribed piecewise linear bottom trace. This follows by subtracting a piecewise linear lifting, approximating the homogeneous part by smooth functions with the same zero traces and interpolating. Both the residual and $T_h$ are continuous in these two gradient norms. Taking mesh sizes after choosing each height transfers Proposition~\ref{res:3} to finite trial pairs. This is an existence argument, not an a priori mesh complexity estimate.

The decay constant $C\simeq7.07$ is conservative. The proof gives no uniform rate as $r$ decreases. Narrow ramps have steeper gradients, and the first term of \eqref{eq:5} grows like $\sqrt H$ at fixed residual.

\subsection{A dual estimate at the end}\label{sec:3.2}

Set $\kappa=d/R^2$, $K_\infty=(a/R^2,1/d)$. The explicit pair $(\kappa\xi,K_\infty)$ models the singular part in the approach of \cite{Gratsch,Chamoin}. On each finite cylinder $\Omega_M=(\mathbb R/d\mathbb Z)\times(0,M)$ require $G\in H^1(\Omega_M)$ and $K\in L^2(\Omega_M;\mathbb R^2)$, including integrability up to the bottom. Require zero bottom trace for $G$ and the divergence test of Section~\ref{sec:2} for $K$. Above some height $H_0\ge0$, impose $G=c_0+\kappa\xi$ and $K=K_\infty$. Divergence then gives unit upward flow on almost every slice. The primal and dual heights may differ. In Sections~\ref{sec:3.2} and~\ref{sec:3.3} take $H$ to be their maximum, which changes neither residual. Define
\begin{equation}\label{eq:6}
\eta_*^2=\int_\Omega (K-A\nabla G)^\top A^{-1}(K-A\nabla G).
\end{equation}
The finite-cylinder assumptions and \eqref{eq:8} below imply $\eta_*<\infty$.

\begin{theorem}\label{res:4}
For any such dual pair and any trial pair of Theorem~\ref{res:1},
\begin{equation}\label{eq:7}
\left|\int g\,d\omega_o-
 \left(c-\int_\Omega\nabla G\cdot A\nabla V\right)\right|
 \le\eta_*\eta .
\end{equation}
The same dual pair works for every bottom datum. Corollary~\ref{res:2} applies with these corrected centers and radii.

\end{theorem}
\begin{proof} First we bound the infinite tail. For $0<x\le d$, $x\cot x\ge\cos x\ge1-x^2/2$. Thus
\[
0\le1-f'\le d^2w(1-w)/2\le \delta_0 e^{-\xi},\qquad \delta_0=d^2/2.
\]
Integration to infinity gives $|q+a/d|\le(\delta_0/d)e^{-\xi}$, and $|1-p|\le \delta_0 e^{-\xi}$. The limiting second column of $A$ multiplied by $\kappa$ is $K_\infty$. For the lower entry of the unscaled column,
\[
\frac{1+q^2}{p}-(1+Q^2)
 =\frac{q^2-Q^2+(1-p)(1+Q^2)}{p}.
\]
The first numerator term is nonpositive and the second is nonnegative. Their magnitudes are bounded by $2Q\delta_0 e^{-\xi}/d$ and $(1+Q^2)\delta_0 e^{-\xi}$ respectively. Since $F(1)=\log(1/\sin 1)-\cot 1<0$ (use $\log x\le x-1$ and $\sin 1+\cos 1>1$), we have $d>1$ and $2Q/d\le1+Q^2$. Taking the larger bound and dividing by $a$ suffices. Consequently
\begin{equation}\label{eq:8}
\eta_{*,\,\xi>H}^2\le
 \frac{Bd\kappa^2\delta_0^2}{2}
 \left[d^{-2}+\left(\frac{1+Q^2}{a}\right)^2\right]e^{-2H}.
\end{equation}
Here the left side denotes the tail contribution to \eqref{eq:6}. Neither field needs finite energy separately.

Let $e=V-U$. On unit bands at height $M>H$, the $L^2$ norm of $\nabla e$ is $O(e^{-M/(2C)})$ by Proposition~\ref{res:3}'s proof. Thus the pairings below converge absolutely by summation. Test the divergence equation with $e$ times a cutoff equal to one below $M$ and falling linearly to zero at $M+1$, using zero bottom trace and density. The cutoff derivative contributes $-\int_M^{M+1}\bar e(\xi)\,d\xi$ since $K_\xi=1/d$ there. Hence
\[
\int_\Omega K\cdot\nabla e=c-U(o).
\]
Test harmonicity with the same cutoff times $G$. The derivative term is $O((1+M)e^{-M/(2C)})$, so $\int_\Omega A\nabla U\cdot\nabla G=0$. Subtraction gives
\[
c-U(o)-\int_\Omega\nabla G\cdot A\nabla V
 =\int_\Omega(K-A\nabla G)\cdot\nabla e .
\]
Weighted Cauchy--Schwarz and Theorem~\ref{res:1}'s energy estimate prove \eqref{eq:7}. \end{proof}

For an exact Galerkin solution on the truncated cylinder with free constant cap, the correction vanishes if the restriction of $G$ belongs to its test space. With approximate integration or rounded coefficients one must enclose the correction. A product bound alone implies no quadratic mesh rate.

\subsection{Midpoint correction and convergence}\label{sec:3.3}

\begin{corollary}[Prager--Synge midpoint \cite{PragerSynge,Synge}]\label{res:5}
Under the hypotheses of Theorem~\ref{res:4}, put $P=K-A\nabla G$ and
\[
m=c-\int_\Omega\nabla G\cdot A\nabla V
 -\frac12\int_{\Omega_H}P\cdot(\nabla V-A^{-1}J).
\]
Then
\begin{equation}\label{eq:9}
\left|\int g\,d\omega_o-m\right|\le\tfrac12\eta_*\eta .
\end{equation}

\end{corollary}
\begin{proof} Write $X=\nabla V-\nabla U$ and $Y=A^{-1}J-\nabla U$. The orthogonality in Theorem~\ref{res:1} gives $\int X^\top A Y=0$. Thus $\|X+Y\|_A=\|X-Y\|_A=\eta$. In the last identity of Theorem~\ref{res:4} substitute $X=(X-Y)/2+(X+Y)/2$. The difference $X-Y$ vanishes above $H$, so its pairing with $P/2$ is precisely the additional term subtracted in $m$. Hence $m-U(o)=\int_\Omega P\cdot(X+Y)/2$, proving \eqref{eq:9} by weighted Cauchy--Schwarz. \end{proof}

\par\medskip\noindent\textbf{Two evaluations of the same output.} Zhang \cite[Theorem 3.1]{Zhang} expresses the signed difference between two evaluations as a pairing of constitutive residuals. Zhang also reports the midpoint of the two evaluations in numerical experiments \cite[Section 6.1]{Zhang}. Since the dual fields have infinite energy at the filled end, we derive the formula for the signed difference directly. Set $W=\nabla V-A^{-1}J$ and define
\[
m_{\rm pot}=c-\int_{\Omega_H}\nabla G\cdot A\nabla V,
 \qquad m_{\rm flux}=c-\int_{\Omega_H}K\cdot W .
\]
Since $G$ has zero bottom trace and $J$ has zero normal trace at the cap, $\int_{\Omega_H}\nabla G\cdot J=0$. Thus, with the sign convention of Corollary~\ref{res:5},
\[
m_{\rm pot}-m_{\rm flux}=\int_{\Omega_H}P\cdot W,
 \qquad m=\tfrac12(m_{\rm pot}+m_{\rm flux}).
\]
All terms are finite because the primal gradient and flux vanish above the cap. The half-product radius in \eqref{eq:9} follows from the orthogonality in Corollary~\ref{res:5}.

The shift of center has magnitude at most $\eta_*\eta/2$, so the interval in \eqref{eq:9} lies inside that in \eqref{eq:7}. The additional integral need not vanish for Galerkin trials.

\begin{corollary}[fixed dual pair]\label{res:6}
For any fixed admissible dual pair and any Lipschitz bottom datum, the radii in \eqref{eq:7} and \eqref{eq:9} tend to zero along the primal sequence of Proposition~\ref{res:3}. The brackets for a proper arc can be made arbitrarily narrow.

\end{corollary}
\begin{proof} The dual residual \eqref{eq:6} is finite and independent of the primal height. Along the sequence of Proposition~\ref{res:3}, $\eta\to0$, so both \eqref{eq:7} and \eqref{eq:9} shrink without a height factor. For an arc, first choose the ramp width to make the smoothing gap arbitrarily small, then reduce the two radii for these fixed data. Let $\gamma_\pm=\int g_\pm\,d\omega_o$ and let $m_\pm,\rho_\pm$ be the respective centers and radii. Then
\[
(m_++\rho_+)-(m_--\rho_-)
 \le \gamma_+-\gamma_-+2(\rho_++\rho_-).
\]
Intersecting the bracket with $[0,1]$ can only decrease its width. \end{proof}

In particular, the explicit pair $G=\kappa\xi$, $K=K_\infty$ works on the whole cylinder. The pointwise estimates used in \eqref{eq:8} hold for every $\xi\ge0$, so the integral in \eqref{eq:6} for this pair is bounded by \eqref{eq:8} with $H=0$. At $H=0$ the square root of the right side of \eqref{eq:8} is about $3.66$. This proves finiteness but is conservative. For a tighter bound, enclose the integral up to a positive height and use \eqref{eq:8} only beyond it. The residual of the explicit pair is a single geometric constant, reusable across all heights, grids and data. To compute \eqref{eq:9} one still evaluates both center corrections, but no dual linear system is needed.

\subsection{When the midpoint is independent of the dual pair}\label{sec:3.4}

\begin{proposition}\label{res:7}
Fix a common height $H$. On $\Omega_H$ let $\mathcal V_N$ be a conforming periodic test space with zero bottom trace and constant top trace, and let $\mathcal S_N$ be a conforming periodic test space with zero top trace and free bottom trace. Write $\mathcal R\nabla u=(u_\xi,-u_v)$. Suppose the admissible flux of Section~\ref{sec:2} satisfies $J=\mathcal R\nabla\psi$ on $\Omega_H$ and that the primal and stream trials satisfy the exact Galerkin equations
\[
\int_{\Omega_H} A\nabla V\cdot\nabla\varphi=0,\qquad
 \int_{\Omega_H} A\nabla\psi\cdot\nabla\chi
 =\int_{\Omega_H}\nabla V\cdot\mathcal R\nabla\chi
\]
for all $\varphi\in \mathcal V_N$ and $\chi\in \mathcal S_N$. Two admissible dual pairs give the same center $m$ in \eqref{eq:9} whenever their differences on $\Omega_H$ satisfy
\[
G_1-G_2=\varphi\in \mathcal V_N,\qquad K_1-K_2=\mathcal R\nabla\chi,\quad\chi\in \mathcal S_N.
\]

\end{proposition}
\begin{proof} Use $W$ from Section~\ref{sec:3.3}. The first correction in $m$ has zero difference by the primal equation since $\nabla V$ vanishes above $H$. Also $\int_{\Omega_H}J\cdot\nabla\varphi=0$ by the zero bottom trace of $\varphi$, periodicity and the zero normal trace of $J$ at the cap. Hence $\int_{\Omega_H}A\nabla\varphi\cdot W=0$. Since $\mathcal R^\top A^{-1}\mathcal R=A$ by \eqref{eq:3}, the stream equation gives
\[
\int_{\Omega_H}\mathcal R\nabla\chi\cdot W
 =\int_{\Omega_H}\bigl(\mathcal R\nabla\chi\cdot\nabla V
 -\nabla\chi^\top A\nabla\psi\bigr)=0 .
\]
The second correction changes by half the pairing of $W$ with $\mathcal R\nabla\chi-A\nabla\varphi$, which therefore vanishes. \end{proof}

The result requires only the stated differences of the dual trials. It does not require solving a dual Galerkin equation. In particular, the bilinear space of Section~\ref{sec:5.2} contains $\kappa\xi$, so the explicit and discrete dual pairs satisfy the difference conditions. With exact integration and exact primal and stream solves, the dual choice can change the radius while leaving the center fixed. With rounded trials, enclose the center for the pair actually used unless the discrepancy is separately bounded.

\section{How to implement the certificate}\label{sec:4}

\begin{enumerate}
\item Enclose the zero of $F$ from Section~\ref{sec:1} by bisection with outward rounding. Work on the fixed horizontal coordinate $v/d$ for interval arithmetic. With $s=v/d$, use $V_v=V_s/d$, $J=(\psi_\xi,-\psi_s/d)$ and area element $d\,ds\,d\xi$.
\item Enclose each arc endpoint using $v=2\arctan((x-a)/d)$ and choose inner and outer rational cuts. Build the two ramps on those cuts, taking account of orientation. Fit both ramps to the mesh and check their width constraints on the chosen arcs.
\item Solve separately for a periodic primal function and a periodic stream function, each constant on the top edge. Use their stored coefficients as exact dyadic trial data, enforcing shared nodes and boundary traces literally. The rotated gradient of the continuous stream function has continuous normal component across every internal edge. Since $\det A=1$, $J^\top A^{-1}J=\nabla\psi^\top A\nabla\psi$, so the same local stiffness matrices serve both problems. For a related use of conjugate potentials in numerical conformal mapping see \cite{Hakula}.
\item Bound the residual integral on each triangle by interval subdivision using the exact matrix $A$, not a quadrature approximation to it. The sine ratios near zero can be evaluated by the removable sinc expansion. Bound $T_h^2$ as well, splitting at $H-h$ if necessary. Use $\beta_h\le B-1$. For \eqref{eq:7} take $K=K_\infty+(\chi_\xi,-\chi_v)$ with periodic $\chi$ zero at and above the cap. Extend $G$ from its constant top value with exact slope $\kappa$. For the explicit alternative, set $\chi=0$ and $G=\kappa\xi$ everywhere and omit both dual solves. Enclose the correction and the finite part of \eqref{eq:6}, then add \eqref{eq:8} to the squared residual or integrate a longer finite portion before applying \eqref{eq:8}. For \eqref{eq:9} also enclose the additional finite integral defining $m$. Sum outward and evaluate Corollary~\ref{res:2}.
\end{enumerate}

As a check, for constant $g$ take $V=g$, $J=0$. Both terms in \eqref{eq:5} and the radii in \eqref{eq:7} and \eqref{eq:9} vanish for every height. For nonconstant data an ordinary linear solver residual alone would miss the flux and cap errors.

\section{Numerical comparison, without certification}\label{sec:5}

\subsection{A reflecting estimator}\label{sec:5.1}

The supplementary program \texttt{kneser\_exit.py} uses a different estimator. On a periodic bilinear mesh of horizontal count $N$ and vertical count nearest $NH/d$, it interpolates the shear and integrates stiffness by two-point Gaussian quadrature in both directions. It uses a reflecting top and an equally weighted top average. Equal weights integrate the piecewise linear trace mean exactly, and the exact mean approaches $U(o)$ by continuity. This does not quantify the effect of reflection. With bottom nodes $\Gamma_0$, remaining nodes $\mathcal I$, stiffness $\mathsf K$ and uniform top weights $\rho$ (zero elsewhere), one solve gives
\[
\mathsf K_{\mathcal I\mathcal I}y=\rho_{\mathcal I},\qquad
 \omega^{(N)}=-\mathsf K_{\Gamma_0\mathcal I}y .
\]
This follows by transposing the discrete harmonic extension. After normalization, adjacent nodal masses are averaged for interval weights, followed by monotone cubic interpolation of cumulative mass. By \eqref{eq:1}, $S_K(0.5)=-\omega_o([0.5,1])$. The arc runs from $s\simeq0.20217$ to $s\simeq0.70525$.

\par\medskip\noindent\begin{minipage}{\linewidth}\small \refstepcounter{table}\label{tab:reflecting}\textbf{Table~\thetable. Reflecting estimates (uncertified).} The comparator is the inverse-function entry $-0.49849837513117$ in \cite[Table~2]{Kouznetsov}. We expect agreement but assume no exact identification of that numerical solution with $S_K$. Neither column supplies a rigorous error estimate.

\par\smallskip\centering\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrr}\toprule

$N$ & $H$ & Estimate at $x=0.5$ & Absolute difference from \cite{Kouznetsov}\\

\midrule

80 & 7 & $-0.49849891486$ & $5.40\cdot10^{-7}$\\

160 & 7 & $-0.49849850961$ & $1.34\cdot10^{-7}$\\

320 & 7 & $-0.49849840874$ & $3.36\cdot10^{-8}$\\

\bottomrule\end{tabular}\end{minipage}\par\medskip

At $N=80$, the values for $H=3,4,8$ were $-0.49849890232$, $-0.49849891484$ and $-0.49849891486$. Mesh rounding also changes vertical spacing. The last digit may depend on the sparse solver. These comparisons establish no convergence order.

\subsection{How large are the residual bounds?}\label{sec:5.2}

For a separate test, use the inner and outer ramps on $0.2\le s\le0.7$ with $r=0.05d$, $H=4d$, $h=d$ and $\beta_h$ replaced by $B-1$. Specifically $g_j(s)=\min(1,\max(0,j+\min(s-0.2,0.7-s)/0.05))$ for $j=0$ (inner) and $j=1$ (outer). This nearby arc puts all ramp corners on grid lines. Use $N$ by $4N$ periodic bilinear cells, sampling \eqref{eq:3} directly at tensor two-point Gauss nodes.

Minimize the discrete primal energy with a free constant top. Solve for $G$ in the zero-bottom test space with load equal to the test function's constant top value. For $\psi$ and $\chi$ minimize the respective squared mismatches with zero top trace and free bottom trace. With $\mathcal R$ as in Section~\ref{sec:3.4}, the primal stream load on a test $\phi$ is $\int_0^d g\phi_v\,dv$ by integration by parts. The dual stream load is $-\int_{\xi<H}K_\infty^\top A^{-1}\mathcal R\nabla\phi$ since $G$ has constant boundary traces. Evaluate the tail numerically with 12-point Gauss integration in $s$ and adaptive quadrature in $\exp(H-\xi)$.

\par\medskip\noindent\begin{minipage}{\linewidth}\small \refstepcounter{table}\label{tab:ramps}\textbf{Table~\thetable. Ramp diagnostics (uncertified).} Each radius concerns one smoothed integral. The center for \eqref{eq:7} agrees with $c$ at the precision displayed.

\par\smallskip\centering\setlength{\tabcolsep}{5pt}\begin{tabular}{rlrrrrr}\toprule

$N$ & Ramp & $c$ & $\eta$ & $\eta_*$ & Radius \eqref{eq:5} & Radius \eqref{eq:7}\\

\midrule

40 & Inner & 0.4455952 & 0.3802 & 0.002345 & 1.096 & $8.92\cdot10^{-4}$\\

40 & Outer & 0.5447163 & 0.3803 & 0.002345 & 1.096 & $8.92\cdot10^{-4}$\\

80 & Inner & 0.4455953 & 0.2112 & 0.001875 & 0.609 & $3.96\cdot10^{-4}$\\

80 & Outer & 0.5447165 & 0.2112 & 0.001875 & 0.609 & $3.96\cdot10^{-4}$\\

160 & Inner & 0.4455954 & 0.1152 & 0.001738 & 0.332 & $2.00\cdot10^{-4}$\\

160 & Outer & 0.5447165 & 0.1153 & 0.001738 & 0.332 & $2.00\cdot10^{-4}$\\

\bottomrule\end{tabular}\end{minipage}\par\medskip

The correction in \eqref{eq:7} was of order $10^{-12}$ or smaller, consistent with roundoff in the discrete solve. At $N=160$ the inner lower endpoint from \eqref{eq:5} is about $0.113497$ using unrounded inputs. The midpoint centers in \eqref{eq:9} are approximately $0.44559542$ and $0.54471658$, with radii $0.00010014$ and $0.00010015$. Combining the inner lower and outer upper endpoints gives the numerical bracket $[0.445495,0.544817]$. The difference between centers accounts for about 99.8\% of its width. These diagnostics concern the nearby arc only and do not bound the error in Table~\ref{tab:reflecting}.

The square root of the tail integral at $H=4d$ is about $0.001644$ by quadrature. Using \eqref{eq:8} directly gives about $0.01741$ instead, increasing the inner radius in \eqref{eq:7} at $N=160$ to roughly $0.00201$. To reduce this overestimate one may integrate farther, for example to $8d$, where the square root of \eqref{eq:8} is about $0.000083$. Verified quadrature and cost comparisons remain future work.

\par\medskip\noindent\textbf{Comparison with the explicit pair.} Applying the same tail quadrature from height zero gives $\eta_*\simeq0.190458$ for the explicit pair of Corollary~\ref{res:6}. For the same inner ramp and primal trials at $N=160$, the resulting midpoint radius is $0.1152496\times0.190458/2\simeq0.01098$. This is about one thirtieth of the radius in \eqref{eq:5}. Solving for the finite-element dual pair reduces the midpoint radius further to about $0.00010014$. This comparison concerns the smoothed integral and uses numerical quadrature throughout.

\par\medskip\noindent\begin{minipage}{\linewidth}\small \refstepcounter{table}\label{tab:midpoint}\textbf{Table~\thetable. Midpoint comparison for (\ref{eq:9}) (uncertified).} Both centers round to the displayed value. The two radius columns use the same primal trials.

\par\smallskip\centering\setlength{\tabcolsep}{5pt}\begin{tabular}{rlrrr}\toprule

$N$ & Ramp & Center $m$ & Explicit radius & Finite-element radius\\

\midrule

40 & Inner & 0.44559574 & 0.03621 & 0.00044577\\

40 & Outer & 0.54471698 & 0.03621 & 0.00044582\\

80 & Inner & 0.44559548 & 0.02011 & 0.00019797\\

80 & Outer & 0.54471666 & 0.02011 & 0.00019800\\

160 & Inner & 0.44559542 & 0.01098 & 0.00010014\\

160 & Outer & 0.54471658 & 0.01098 & 0.00010015\\

\bottomrule\end{tabular}\end{minipage}\par\medskip

The two centers differed by less than $10^{-12}$ in all six of our runs. Proposition~\ref{res:7} explains this agreement. On these rectangular cells the mixed products $\nabla V\cdot\mathcal R\nabla\chi$ and $J\cdot\nabla\varphi$ are integrated exactly by the tensor Gauss rule because the trial functions are bilinear. The remaining cancellations use the same quadrature in the stiffness matrices and the corrections, with $\mathcal R^\top A^{-1}\mathcal R=A$ at each node. Thus the argument also applies to the quadrature centers in exact arithmetic. Agreement of these centers alone gives no bound on quadrature error.

\subsection{Reproduction}\label{sec:5.3}

Save the four ancillary files from \texttt{anc/} together. The manifest \texttt{SHA256SUMS.log} lists the SHA-256 digests of both Python scripts and \texttt{README.json}. Concatenate the two lines below to obtain the SHA-256 digest of the manifest.

{\small
\begin{verbatim}
3a432d0f0f0becaed278682d3cd60619
44c168eef6d1d0a0cf8848d3283d33a6
\end{verbatim}
}

Run the following in that directory with Python 3.12.16, NumPy 2.3.5 and SciPy 1.17.0.

{\small
\begin{verbatim}
python kneser_exit.py --grid 80 160 320 --height 7
python exit_residual.py
\end{verbatim}
}

For the height check use \texttt{-{}-grid 80 -{}-height H} with heights 3, 4 and 8 in turn. The README gives the output columns and instructions for environments with restricted module search paths.

\section*{AI disclosure}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used to develop and verify the proofs, investigate prior work, implement and test the numerical methods, draft and revise the manuscript, and prepare and check the \LaTeX{} source and PDF. Claude Opus 5.6 provided AI review of successive drafts and proposed the sharper constants in \eqref{eq:5} and the dual construction in \eqref{eq:7}, as well as the midpoint application in \eqref{eq:9} and the sign refinement in \eqref{eq:8}. The review also suggested the comparison with the explicit dual pair in Section~\ref{sec:5.2} and the center invariance proved in Proposition~\ref{res:7}, and identified the connection with \cite{Zhang}. These arguments were rederived and the numerical comparison was implemented separately during revision.

\end{document}